\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[a4paper,textwidth=157mm,textheight=239mm,headheight=14pt,headsep=16pt,centering]{geometry}
\usepackage[expansion=false]{microtype}
\usepackage{xcolor,booktabs,enumitem,array,tabularx}
\usepackage[hyphens]{url}
\definecolor{ink}{HTML}{183B50}
\definecolor{sea}{HTML}{16625D}
\definecolor{CrossRef}{HTML}{B51F38}
\definecolor{CiteLink}{HTML}{1753AE}
\definecolor{PaperLink}{HTML}{00734F}
\usepackage[colorlinks=true,linkcolor=CrossRef,citecolor=CiteLink,urlcolor=PaperLink,filecolor=PaperLink,bookmarksnumbered=true,bookmarksdepth=2]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\newtheorem{hypothesis}[theorem]{Hypothesis}
\theoremstyle{remark}

\numberwithin{equation}{section}
\setlist{leftmargin=2em,topsep=3pt,itemsep=2pt}

\AtBeginDocument{%
  \setlength{\abovedisplayskip}{6.5pt plus 2pt minus 3pt}%
  \setlength{\belowdisplayskip}{6.5pt plus 2pt minus 3pt}%
  \setlength{\abovedisplayshortskip}{3pt plus 2pt}%
  \setlength{\belowdisplayshortskip}{6pt plus 2pt minus 2pt}}
\allowdisplaybreaks[2]
\author{Santiago Pineda Montoya}
\address{Departamento de Matem\'aticas, Facultad de Ciencias, Universidad Nacional de Colombia, Medell\'in 050034, Colombia}
\email{sapinedamo@unal.edu.co}
\date{Revised version of the \href{https://www.alphaxiv.org/abs/2612.strict-selmer-class-groups-division-towers}{alphaXiv preprint}, 15 December 2026}

\newcommand{\Norm}{\mathrm N}
\newcommand{\Fp}{\mathbb F_p}

\newcommand{\ord}{\operatorname{ord}}

\newcommand{\QQ}{\mathbb Q}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\sel}{\operatorname{Sel}}
\newcommand{\selz}{\operatorname{Sel}^{0}}
\newcommand{\cl}{\operatorname{Cl}}
\newcommand{\gal}{\operatorname{Gal}}
\newcommand{\homg}{\operatorname{Hom}}
\newcommand{\sha}{\mathcal T}
\newcommand{\A}{\mathcal A}
\newcommand{\loc}{\operatorname{loc}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\coker}{\operatorname{coker}}
\newcommand{\F}{\mathbb F}
\newcommand{\ov}{\overline}
\title[Class groups in elliptic division towers]{Strict Selmer groups and class group quotients\\ in elliptic division towers}
\subjclass[2020]{Primary 11G05, 11R29. Secondary 11G15, 11R34, 11F80}
\keywords{Division fields, ideal class groups, strict Selmer groups, elliptic non-Wieferich primes, local divisibility}
\hypersetup{pdftitle={Strict Selmer groups and class group quotients in elliptic division towers},pdfauthor={Santiago Pineda Montoya},pdfsubject={Implications of Beal's conjecture, XIb}}
\begin{document}
\begin{abstract}
For an elliptic curve over the rationals and a non-anomalous
prime $p\ge5$ of good reduction, we identify equivariant maps
from the class group of the $p^m$-division field to $E[p^a]$
with a strict Selmer group, simultaneously for $m\ge a\ge1$,
under a local condition at the bad primes. We then remove that
condition over number fields by computing the local filtration at
multiplicative places. For fixed coefficient level $a$ the groups
stabilize by field level $a+\max_v v_p(-v(j))$, with the maximum
taken over multiplicative places away from $p$ and set to zero if there are none.
This holds when $p$ is unramified and good non-anomalous at all
places above it, and under a more general scalar criterion.
A scalar in the decomposition group gives the required cohomological vanishing
without a global image hypothesis. We determine the contribution
of the Mordell--Weil lattice by one local index. A non-Wieferich
point gives a direct sum formula even when the Tate--Shafarevich
group is not known to be finite. We compute the quotient detected
by the torsion representation at every level for the curve
$43.\mathrm{a}1$ and $p=13$. Conditional prime counts follow from
fixed-field radical estimates. We also relate the product of
successive minima for arbitrary simultaneous formal depths to the
orders of the Kummer subgroups in the comparison.
For any finitely ramified $p$-adic lattice with a nontrivial
global residual scalar, we prove stabilization by $m=a+O(1)$
without local scalar conditions. For every abelian variety over a number field at any prime $p$, the logarithm to base $p$ of the order of the equivariant Hom group is $r_\infty a+O(1)$ uniformly in $m\ge a$. We also determine the leading term for the detected class group
quotient. For elliptic curves at all primes the first slope
is the corank of the fine Selmer group. We obtain a joint divisibility
of class numbers for composita of elliptic division fields.
\end{abstract}
\maketitle
\markboth{Implications of Beal's conjecture, XIb}{Class groups in elliptic division towers}
\setcounter{tocdepth}{1}
\tableofcontents
\section{Introduction}
Let $E/\QQ$ be an elliptic curve. The field over which its
$p^m$-torsion becomes rational carries a distinguished Galois
representation. The part of its class group visible through maps
to $E[p^a]$ can be studied by restricting Kummer classes to that
field. There are two issues. A locally unramified class upstairs
need not have a prescribed local condition downstairs without
control of restriction. Even when restriction is understood, the
image of the global Mordell--Weil group in the local group at $p$
can have positive index.

Prasad and Shekhar \cite{PS} compare class group quotients at the
first level with Selmer and Tate--Shafarevich groups. Hiranouchi
\cite{H} obtains class number lower bounds from the rank in the
absence of local $p$-torsion. Hiranouchi and Ohshita \cite{HO}
study related quotients using fine Selmer groups in a cyclotomic
tower. Dainobu \cite{Da} studies everywhere unramified rational
points, including an example at $13$ that we revisit below.
Ray and Weston \cite{RW} consider statistics both for varying
curves and for varying primes. Here we fix a curve and a prime
and vary the field level and the coefficient level separately.
We retain the local divisibility index in the answer.

Theorem~\ref{fieldcomparison} gives the general form, also for
base fields of degree larger than one. For example, when all the
multiplicative discriminant exponents are prime to $p$, stabilization
starts at $m=a$, even if a bad completion contains $p$-torsion. At
such places the stable condition permits all local classes.
At a split multiplicative place with discriminant exponent divisible
by $p^d$ exactly, Kummer classes must instead meet a component-group
condition which weakens one step at a time for $m-a<d$.
Corollary~\ref{fieldindex} replaces one local divisibility index
by the elementary divisors of a matrix.

\subsection{Statement of the comparison}
Fix a prime $p$. Write $R_a=\ZZ/p^a\ZZ$, $M_a=E[p^a]$,
$F_m=\QQ(E[p^m])$ and $G_m=\gal(F_m/\QQ)$. For $m\ge a$
the action on $M_a$ factors through $G_m$. Define
\[
 \A_{m,a}=\homg_{G_m}(\cl(F_m),M_a).
\]
Here $\cl$ is the ordinary ideal class group, the maps are
additive and $G_m$ acts on ideals in the natural way. Write
$r=\operatorname{rank}E(\QQ)$ and
\[
 \sha=\ker\left(H^1(\QQ,E)\longrightarrow
                      \prod_v H^1(\QQ_v,E)\right)
\]
for the Tate--Shafarevich group. We use continuous Galois cohomology.
The $p^a$-Selmer group $\sel_a$ is the subgroup of $H^1(\QQ,M_a)$
whose localization at every place is in the Kummer image of
$E(\QQ_v)/p^a E(\QQ_v)$. Write
$\selz_a=\ker(\sel_a\to H^1(\QQ_p,M_a))$.

\begin{hypothesis}\label{good}
The prime $p\ge5$ is of good reduction, $p\nmid N_p=\#E(\Fp)$,
and $E(\QQ_\ell)[p]=0$ at each prime $\ell$ of bad reduction.
\end{hypothesis}
The middle condition is called non-anomalous reduction.
For fixed $E$ the bad-prime condition removes only finitely many
$p$. Indeed, each $E(\QQ_\ell)$ has an open pro-$\ell$ subgroup
of finite index. For $p\ne\ell$ any $p$-torsion injects into the
corresponding finite quotient.

\begin{theorem}\label{all}
Assume Hypothesis~\ref{good}. Simultaneously for $m\ge a\ge1$,
restriction followed by class field theory induces an isomorphism
of $R_a$-modules
\[
                     \selz_a\xrightarrow{\ \sim\ }\A_{m,a}.
\]
For fixed $a$ the pullbacks by ideal norms from level $m$ to
level $m'\ge m$ are isomorphisms. If there exists $P\in E(\QQ)$
with
\begin{equation}\label{nw}
                 [N_p]P\not\equiv O\pmod{p^2},
\end{equation}
then $r\ge1$ and there is a noncanonical isomorphism
\[
                 \A_{m,a}\simeq R_a^{\,r-1}\oplus\sha[p^a].
\]
No assumption on the finiteness of $\sha$ is needed.
\end{theorem}
The congruence is on the smooth proper model over $\ZZ_p$.
A prime satisfying \eqref{nw} is called non-Wieferich for $P$.
The local index formula below also treats the case in which all
rational points fail \eqref{nw}.

\subsection*{Relation to earlier and concurrent work}
The pair $(43.\mathrm{a}1,13)$ already appears in
\cite[Example~5.2]{Da}. See also Dainobu's $p$-adic $L$-function
criterion~\cite[Theorem~A and Example~1.4]{DaL}.
For $P=(0,0)$ Dainobu already proves $v_{13}(\#\cl(F_n))\ge 2n$ for $n=1,2$
and obtains $E[13]$ as a quotient after semisimplification at
level one. In~\cite[Example~1.4]{DaL} he also records
$v_{13}(\log_\omega P)=3$ for the N\'eron differential
and $v_{13}(\#\sha)=0$. We compute the exact contribution as the two
levels vary. In particular the group of equivariant maps is cyclic
of order $13^{\min(a,2)}$ for every $m\ge a\ge1$.
This description concerns what is detected by the chosen torsion
module. It leaves the other components of the class group open.
The condition that the full Mordell--Weil localization vanish
modulo $p$, studied in~\cite{Wap26}, concerns the first step of
the filtration by local indices. We keep that index at each level.
For simultaneous depth conditions, Maciejewski~\cite[\S5]{Mac26}
gives bounds for a first minimum and an identity in rank one.
Theorem~\ref{allminima} treats the product of all successive minima,
allowing the required depth to vary from prime to prime. It also
expresses the local factors through the Kummer subgroups of the
class group Hom spaces.

The Tamagawa criterion in \cite[Corollary~3.3]{Da} tests Kummer
classes over the maximal unramified extension of the base completion.
We test the restriction of arbitrary cohomology classes to inertia
\emph{after} adjoining the division points. These inertia groups
differ at multiplicative places. The formula in
Theorem~\ref{fieldcomparison} retains this difference even when
$p$ divides the local discriminant exponent. Hiranouchi and Ohshita
\cite[Theorem~1.1, Remark~1.5 and Corollary~1.8]{HO} already
compare fine Selmer groups with a class group quotient up to
bounded kernel and cokernel. Their Hom group uses ideals with
$p$ inverted and equivariance over $\QQ(\mu_{p^n})$, with
coefficient and field levels both equal to $n$. Their
asymptotic involves cyclotomic Iwasawa invariants. Here we keep
the base of equivariance fixed, use ordinary class groups and
allow two independent levels. The two slopes below pertain to
these fixed-base groups.

A different comparison in Iwasawa theory concerns fine Selmer
groups of congruent representations over admissible Lie extensions
\cite{KM}. In Theorem~\ref{uniformtower} we work at finite
levels in the varying torsion field and allow the inertia
conditions to be determined by the entire representation.
One global residual scalar suffices for this version.
Theorem~\ref{growth} gives bounded kernel and cokernel for
arbitrary abelian varieties at every prime, uniformly in both levels.
For class-number lower bounds in towers attached to abelian
varieties or lattices see Garnek~\cite{Gar} and Ohshita
\cite[Theorem~1.1 and Corollary~1.3]{Oh}. The latter imposes
absolute irreducibility on the residual representation. Our
formula controls the equivariant Hom group from both sides.
Theorem~\ref{secondrate} gives the exact leading term for the
detected quotient, including reducible representations.
Theorem~\ref{fine} identifies the first slope with a fine Selmer
corank in particular for every elliptic curve.
Corollary~\ref{slopes} specializes the resulting class-number bounds. Corollaries~\ref{multislope} and~\ref{joint} treat class numbers in composita.

\subsection{Proof strategy and dependencies}
The comparison at a fixed prime is unconditional under the stated
local hypotheses. In Section~\ref{scalarsection} we produce a
scalar acting nontrivially modulo $p$ in the local Galois image.
The same element works for the global image. This gives the
inflation--restriction isomorphism and forces every unramified
equivariant homomorphism at $p$ to vanish locally.
Section~\ref{compare} identifies the other local conditions.
Section~\ref{index} uses the formal logarithm to compute the
Mordell--Weil term and the obstruction from $\sha$. In
Section~\ref{quotient} absolute irreducibility is used only for
describing a quotient of the class group itself. Section~\ref{ex}
computes an example. Section~\ref{generalfield} gives the local
calculation that removes the bad-prime condition, using the same
global restriction map. Section~\ref{lattice} treats the simultaneous
depth lattice. The conditional counts in Section~\ref{primecount}
and the last asymptotic in Section~\ref{lattice} have separate
inputs. Neither follows here from the assertion about primitive
sums of three powers in Beal's conjecture. Section~\ref{tower} is
independent of these conditional inputs. It passes first to the
kernel of the full representation, then compares continuous
characters there with characters at finite levels. The local
vanishing used to interpret the resulting slope is separate from
the global scalar theorem used to prove bounded control.

\section{A scalar in the local image}\label{scalarsection}
Throughout Sections~\ref{scalarsection}--\ref{index} we assume
Hypothesis~\ref{good} unless explicitly stated otherwise.
Choose an embedding $\ov{\QQ}\hookrightarrow\ov{\QQ}_p$ and let
$D_m\subseteq G_m$ be the corresponding decomposition group. We
use the reduction sequence and formal group of a good integral
Weierstrass equation, as in \cite[Chaps.~IV, V and VII]{AEC}.
Write $E_1(\QQ_p)$ for the kernel of reduction. The formal
logarithm identifies this group with $p\ZZ_p$ for $p\ge5$.
Since $p\nmid N_p$, in particular $E(\QQ_p)[p]=0$.

\begin{lemma}\label{scalar}
For any elliptic curve with good reduction at $p\ge5$ and
$p\nmid N_p$, the group $D_m$ contains a scalar $\lambda I$
with $\lambda-1\in R_m^\times$ at every level $m\ge1$.
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{scalar}]
We first work modulo $p$. In the ordinary case reduction gives
a one-dimensional quotient of $M_1$ isomorphic to
$\widetilde E[p](\ov{\Fp})$, with unramified character $\psi$.
To see the dimension directly, the power series for $[p]$ on
the formal group reduces to a series of initial degree $p$.
Weierstrass preparation gives $p$ roots in the open unit disk,
including zero, counted without multiplicity in characteristic
zero. Thus the reduction kernel in $M_1$ has order $p$, and
the image fills the geometric $p$-torsion of the ordinary
special fibre. The determinant is the cyclotomic character
$\chi$ by the Weil pairing. In a basis adapted to reduction,
the two diagonal characters are $\chi\psi^{-1}$ and $\psi$.

Take an arithmetic Frobenius lift $\sigma$ and put
$b=\psi(\sigma)$. The inequality $b\ne1$ follows from
$p\nmid N_p$. Inertia maps onto $\Fp^\times$ by $\chi$,
since $\QQ_p(\mu_p)/\QQ_p$ is totally ramified. Choose inertia
$\tau$ with $\chi(\tau)=b^2/\chi(\sigma)$. Then $\tau\sigma$
has equal diagonal entries $b$. Its $p$-th power is $bI$,
because its unipotent factor has order dividing $p$.

In the supersingular case all points of $M_1$ reduce to the
identity. The first unit coefficient of the $p$-series is now
in degree $p^2$. If $z$ is the parameter of a nonzero point of
$M_1$ and $v(p)=1$, then
\[
                         v(z)=\frac1{p^2-1}.
\]
Indeed in $[p](z)/z$ the constant has valuation one, the terms
of degrees $1$ through $p^2-2$ have valuation greater than one,
and all terms after degree $p^2-1$ have valuation strictly greater
than $(p^2-1)v(z)$. The least valuation must be attained twice.
Consequently the ramification index of $\QQ_p(E[p])$ is
divisible by $p^2-1$. The order of $D_1$ is divisible by that
integer, whereas its determinant image has order dividing $p-1$.
The kernel of the determinant has even order and contains an
involution. In $\operatorname{SL}_2(\Fp)$ for odd $p$ the only
involution is $-I$, since an involution is diagonalizable and
has determinant one.

In either case choose a lift $g\in D_m$ of the resulting
nonidentity scalar $bI$ in $D_1$, using $b=-1$ in the second
case. With any lift $\widetilde b\in R_m^\times$ of $b$ one has
$g=\widetilde b(I+pB)$ for a matrix $B$ over $R_m$.
Successive $p$-th powers raise the congruence depth of $I+pB$
by at least one, by the binomial expansion. Therefore
$g^{p^{m-1}}$ is scalar and still reduces to $bI$.
\end{proof}

\begin{corollary}\label{vanish}
If $J=D_m$ or $G_m$ and $1\le a\le m$, then
$H^i(J,M_a)=0$ for every $i\ge0$.
\end{corollary}
\begin{proof}[Proof of Corollary~\ref{vanish}]
Take the central cyclic subgroup generated by the scalar.
Its generator minus one is invertible on $M_a$. The cyclic
resolution shows that all its cohomology vanishes, including
degree zero. More explicitly, its norm operator is zero because
its product with the generator minus one vanishes. The
Hochschild--Serre spectral sequence for this normal subgroup
now has zero second page. This argument works for both groups
with the very same scalar.
\end{proof}
\section{Restriction and unramified classes}\label{compare}
We recall the class field theory and Galois cohomology facts
used here in the form of \cite{NSW}. Let
$\Gamma_L=\gal(\ov{\QQ}/L)$ for a number field $L$. For the
local argument the same notation denotes an absolute local
Galois group.

\begin{proposition}\label{strict}
Under Hypothesis~\ref{good} restriction identifies $\selz_a$
with $\A_{m,a}$, compatibly with norm pullback.
\end{proposition}
\begin{proof}[Proof of Proposition~\ref{strict}]
The inflation--restriction sequence gives
\[
 0\longrightarrow H^1(G_m,M_a)\longrightarrow H^1(\QQ,M_a)
 \longrightarrow H^1(F_m,M_a)^{G_m}
 \longrightarrow H^2(G_m,M_a).
\]
The end groups vanish by Corollary~\ref{vanish}. Since $\Gamma_{F_m}$
acts trivially on $M_a$, the invariant group consists of continuous
homomorphisms $\Gamma_{F_m}\to M_a$ equivariant under $G_m$.
Conjugation on the source is independent of the choice of lift
after abelianization. By Artin reciprocity the subgroup unramified
at every finite place is $\A_{m,a}$. There are no real places
of $F_m$ since it contains $\mu_p$. We identify its inverse
image place by place.

\emph{The prime $p$.}
Let $L$ be the indicated completion of $F_m$.
An unramified homomorphism on $\Gamma_L$ factors through the
absolute Galois group of the residue field. The conjugation
action of $D_m$ on this quotient is trivial, because the quotient
embeds in the abelian absolute Galois group of $\Fp$.
Equivariance puts the image in $M_a^{D_m}=0$. Thus the restriction
to $L$ is zero. As $H^1(D_m,M_a)=0$, local restriction from
$\QQ_p$ is injective and the original local class is zero.
The converse is immediate.

\emph{Good primes $\ell\ne p$.}
The division field is unramified there by good reduction, and
the inertia group is unchanged by this unramified base change.
Thus the original class must be unramified. Conversely, the
restriction of any unramified class is unramified. The unramified
subgroup downstairs is precisely the Kummer subgroup. In fact
multiplication by $p^a$ is finite \'etale on the good model and
a division point of any integral section exists over an
unramified extension. This gives inclusion. For equality, the
unramified subgroup is $M_a/(\operatorname{Frob}_\ell-1)M_a$.
Its order equals that of the kernel of the same endomorphism,
namely $\#\widetilde E(\F_\ell)[p^a]$. The kernel of reduction
is uniquely divisible by $p^a$, so the Kummer subgroup has
this same order.

\emph{Bad primes and infinity.}
For bad $\ell$ we have $M_a^{\Gamma_{\QQ_\ell}}=0$ by the
hypothesis at $p$-torsion. The Weil pairing identifies $M_a$
with its Cartier dual. Local Tate duality therefore gives
$H^2(\QQ_\ell,M_a)=0$. The local Euler characteristic formula
at $\ell\ne p$ says that
$\#H^1=\#H^0\cdot\#H^2=1$. At the real place cohomology in
positive degree vanishes because $p$ is odd. This proves the
claimed correspondence.

Finally restriction through $F_m$ to $F_{m'}$ agrees with
direct restriction. On abelian Galois groups the map induced by
inclusion corresponds to the ideal norm under reciprocity. Hence
pullback by the norm on $\A_{m,a}$ identifies with the identity
on $\selz_a$ and is an isomorphism. This conclusion concerns
the indicated maps, irrespective of surjectivity of the full
class group norm.
\end{proof}

\section{The index of the local image}\label{index}
For a minimal integral model at $p$ let $\log_E$ be the formal
logarithm with leading coefficient one in $t=-x/y$. Define
\[
 u_p(Q)=p^{-1}\log_E([N_p]Q)\in\ZZ_p,\qquad Q\in E(\QQ_p).
\]
This homomorphism identifies $E(\QQ_p)/p^a E(\QQ_p)$ with $R_a$.
Indeed, inclusion of $E_1(\QQ_p)$ induces an isomorphism on these
quotients because its cokernel has order $N_p$ prime to $p$.
On $E_1$ the map is the isomorphism $p^{-1}\log_E$ multiplied
by the unit $N_p$. In particular \eqref{nw} means $u_p(P)$ is
a unit. More generally for $Q$ of infinite order,
\[
 v_p(u_p(Q))=v_p(t([N_p]Q))-1,
\]
since the formal logarithm preserves valuation on $p\ZZ_p$.
For example, integrating the invariant differential shows that
the term of degree $i\ge2$ has coefficient of valuation at
least $-v_p(i)$, so every such term has strictly larger
valuation than the linear term on this disk.

For $r>0$ choose points $P_1,\ldots,P_r$ giving a basis modulo
torsion and write
\[
  d_p=\min_i v_p(u_p(P_i)), \qquad h_a=\min(a,d_p).
\]
Every $u_p(P_i)$ is nonzero, since its vanishing would imply
$[N_p]P_i=O$ in the formal group. Torsion maps to zero.
Consequently $p^{d_p}\ZZ_p$ is the ideal generated by the image
of $E(\QQ)$ and is independent of the basis. A change of good
parameter multiplies the normalized logarithm by a unit.
We set $R_0=0$.

\begin{proposition}\label{indexprop}
Assume Hypothesis~\ref{good} and $r>0$. There is a homomorphism
$\delta_a:\sha[p^a]\to R_a/p^{d_p}R_a$ and an exact sequence
\[
 0\longrightarrow R_a^{\,r-1}\oplus R_{h_a}
  \longrightarrow\A_{m,a}
  \longrightarrow\ker\delta_a\longrightarrow0 .
\]
The first term is identified noncanonically. If $\sha[p]=0$,
the first arrow is an isomorphism for every $m\ge a$.
\end{proposition}
\begin{proof}[Proof of Proposition~\ref{indexprop}]
The Kummer sequence and the definition of $\sha$ give
\[
 0\longrightarrow E(\QQ)/p^a E(\QQ)\longrightarrow
 \sel_a\longrightarrow\sha[p^a]\longrightarrow0.
\]
The first group is free of rank $r$ over $R_a$, since
$E(\QQ_p)[p]=0$. The Kummer condition at $p$ defines a map
$\loc_p:\sel_a\to R_a$ using $u_p$. Its restriction to the
first term is the row of the $u_p(P_i)$ reduced modulo $p^a$.
Elementary column operations reduce this row to
$(p^{d_p},0,\ldots,0)$, including the zero case if $d_p\ge a$.
The kernel is therefore $R_a^{r-1}\oplus R_a[p^{d_p}]$ and
the last summand is isomorphic to $R_{h_a}$.

For $z\in\sha[p^a]$ take any lift to $\sel_a$ and reduce its
localization modulo $p^{d_p}R_a$. This is the well-defined
$\delta_a(z)$. Exactly when it is zero we can subtract a global
Kummer class to obtain a lift in $\selz_a$. Apply
Proposition~\ref{strict} to get the sequence. Finally
$\sha[p]=0$ forces $\sha[p^a]=0$ for every $a$.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{all}]
A point satisfying \eqref{nw} has infinite order, since its
image under $u_p$ is a unit. Thus $r>0$ and $d_p=0$.
The left term in Proposition~\ref{indexprop} is free, say $U$,
and the right term is all of $\sha[p^a]$. This finite group is
a quotient of the finite Selmer group. For a cyclic summand of
order $p^j$ lift a generator to $x\in\A_{m,a}$. Then
$p^j x\in U[p^{a-j}]=p^jU$ because $U$ is free over $R_a$.
Subtracting an element of $U$ from $x$ gives a lift killed by
$p^j$. Lifting every cyclic summand this way splits the sequence.
\end{proof}

\begin{corollary}\label{rankone}
In rank one, if $\sha[p]=0$ and $P$ generates modulo torsion,
then under Hypothesis~\ref{good} one has
$\A_{m,a}\simeq R_{\min(a,d_p)}$. In particular the following
are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The prime $p$ is non-Wieferich for $P$.
\item $\A_{1,1}=0$.
\item $\A_{m,a}=0$ for every $m\ge a\ge1$.
\end{enumerate}
\end{corollary}
\begin{proof}[Proof of Corollary~\ref{rankone}]
Apply Proposition~\ref{indexprop}. At level $a=1$ the vanishing
of $R_{\min(1,d_p)}$ detects exactly $d_p=0$.
\end{proof}

For rank zero the same construction simply identifies $\A_{m,a}$
with the kernel of the localization $\sha[p^a]\to R_a$, since
there is a unique Selmer lift. This illustrates why subtracting
one from the dimension always requires control of localization.

\section{The quotient detected by the torsion module}\label{quotient}
There need not be a semisimple decomposition of the class group.
We use instead the quotient on which the maps in $\A_{m,a}$
jointly separate points,
\[
 B_{m,a}=\cl(F_m)\big/\bigcap_{f\in\A_{m,a}}\ker f .
\]
This quotient can be much smaller than the full $p$-primary group.

The following description is a special case of the mechanism
in Ohshita~\cite[Lemma~2.10]{Oh}. Indeed, include $E[p^a]$ in
$E[p^m]$ and view the maps by reciprocity as characters of the
absolute Galois group over $F_m$. They factor through the
extension unramified outside a fixed set containing the primes
above $p$, the bad primes and infinity. In his setting the lemma
gives order $(\#\A_{m,a})^2$ for the quotient by their common
kernel. This already gives surjectivity onto the target in the
proof below by comparing orders. We include an elementary
argument independent of the other hypotheses of that paper.

\begin{theorem}\label{detected}
Suppose $E[p]$ is absolutely irreducible over $\Fp$ as a Galois
module. If $\A_{m,a}\simeq\bigoplus_{i=1}^s R_{b_i}$ with
$1\le b_i\le a$, then as $G_m$-modules
\[
 B_{m,a}\simeq\bigoplus_{i=1}^s E[p^{b_i}].
\]
In particular $(\#\A_{m,a})^2$ divides $\#\cl(F_m)$.
\end{theorem}
\begin{proof}[Proof of Theorem~\ref{detected}]
Choose generators $f_i$ of the indicated summands. Since each is
killed by $p^{b_i}$ it takes values in $E[p^{b_i}]$. Consider
their joint image $U$ in $V=\bigoplus_i E[p^{b_i}]$. Modulo $pV$
the target identifies with $E[p]^s$ by multiplication by
$p^{b_i-1}$ on the $i$-th component. The resulting maps
$p^{b_i-1}f_i$ are linearly independent over $\Fp$ in $\A_{m,a}[p]$.

If $U$ failed to fill $V/pV$ after reduction, its image would
be a proper submodule of a direct sum of copies of one simple
module. The quotient would admit a nonzero map to $E[p]$,
since such a direct sum is semisimple. By absolute irreducibility
every endomorphism of $E[p]$ commuting with $G_m$ is scalar.
This would give a nonzero linear relation among the reduced maps,
a contradiction. Hence $U+pV=V$, and iteration gives $U=V$
since $p^aV=0$. The kernel of the joint map is the intersection
in the definition of $B_{m,a}$, because the $f_i$ generate
$\A_{m,a}$. Taking orders proves the divisibility.
\end{proof}

In particular, under the hypotheses of Theorem~\ref{all} with
\eqref{nw} and absolute irreducibility,
$p^{2a(r-1)}(\#\sha[p^a])^2$ divides the class number of $F_m$.
The comparison of Hom groups itself did not use irreducibility.

\section{The curve of conductor 43 at the prime 13}\label{ex}
Dainobu \cite[Example~5.2]{Da} studies the point
\[
        P=(0,0)\quad\text{on}\quad E:y^2+y=x^3+x^2
\]
at the first two levels. Its unusual local divisibility determines
the exact answer at every level.

\begin{theorem}\label{conductor43}
For this curve and $p=13$ one has, for all $m\ge a\ge1$,
\[
   \A_{m,a}\simeq\ZZ/13^{\min(a,2)}\ZZ,\qquad
   B_{m,a}\simeq E[13^{\min(a,2)}].
\]
The second isomorphism respects the $G_m$-action. In particular
$13^4\mid\#\cl(F_m)$ for every $m\ge2$.
\end{theorem}
\begin{proof}[Proof of Theorem~\ref{conductor43}]
\emph{Local hypotheses and irreducibility.}
The integral model has discriminant $-43$ and $c_4=16$.
At $43$ the reduction is multiplicative of type $\mathrm I_1$.
The component group is trivial and the nonsingular special
fibre has order $42$ or $44$, both prime to $13$. Since the
formal group there is pro-$43$, there is no rational $13$-torsion
over $\QQ_{43}$. Counting solutions over $\F_{13}$ for
$x=0,\ldots,12$ gives
\[
 (2,2,2,0,2,2,0,2,2,2,0,0,2).
\]
The point at infinity gives $N_{13}=19$, as required.
Over $\F_3$ the three counts are $(2,1,2)$, so Frobenius
at $3$ has polynomial $X^2+2X+3$. Its discriminant is
$5\bmod 13$, a nonsquare. Hence $E[13]$ is irreducible.
Any invariant line over $\ov{\F}_{13}$ would be an eigenline
of complex conjugation. Those two lines are defined over
$\F_{13}$, since complex conjugation is an involution of
determinant $-1$. Thus the representation is absolutely irreducible.

\emph{Global inputs.}
Since the only bad reduction is multiplicative at $43$, the
conductor is $43$. We use the identification of this equation
with $43.\mathrm{a}1$, its rank one and its $\Gamma_0(43)$-optimality
from the tables~\cite{LMFDB}. See also~\cite[Example~5.2 and
Remark~5.3]{Da}. For the $13$-primary assertion one need not
read off an exact integer from a numerical approximation to the
analytic order. In the optimal range of conductor below $5000$,
Miller~\cite[proof of Theorem~7.4]{Miller} records that the only
possible prime divisors of a nontrivial analytic order are at
most $7$. Its $13$-valuation is therefore zero.
Miller's Theorem~7.7 applies in rank one since we proved
irreducibility at $13$, and identifies that valuation with
$v_{13}(\#\sha)$. Hence $\sha[13]=0$. See also the verification
of the rank-at-most-one formula in~\cite[Theorem~1.1]{CMiller}.
These global inputs incorporate published computations.

\emph{Primitivity at $13$.}
In this rank-one situation it suffices to check
$P\notin13E(\QQ)$. The point $Q=7P=(21,-99)$ has the following
multiples over $\F_{97}$.
\[
\begin{array}{c|rrrrrrr}
 k&1&2&3&4&5&6&7\\\hline
 x(kQ)&21&81&10&56&37&32&32\\
 y(kQ)&95&44&45&80&91&28&68
\end{array}
\]
Since $7Q=-6Q$ after reduction and $Q\ne O$, its order is $13$.
If $P$ were divisible by $13$ then so would be $Q$, producing
a point of order $169$ over $\F_{97}$. This contradicts
$98+2\sqrt{97}<169$. Thus the coefficient of $P$ on a global
basis modulo torsion is a $13$-adic unit.

\emph{The local index.}
The following short calculation avoids evaluating either coordinate
of $19P$. Write $(x_k,y_k)=kP$. Start at $2P=(-1,-1)$ and use
$s_k=y_k/x_k$, $x_{k+1}=s_k^2-1-x_k$ and
$y_{k+1}=-s_kx_{k+1}-1$. These are the chord formulas through $P$.
They give the intermediate entries
\[
\begin{array}{c|rrrrrrrr}
 k&3&4&5&6&7&8&9&10\\\hline
 x_k&1&2&-3/4&-2/9&21&11/49&-140/121&209/400\\
 y_k&-2&3&1/8&-28/27&-99&20/343&-931/1331&-10527/8000
\end{array}
\]
and hence
\[
 x_{10}-x_9=\frac{13^3\cdot37}{48400},\qquad
 y_{10}-y_9=-\frac{6563437}{10648000}.
\]
The second numerator and both denominators are $13$-adic units.
The slope of the chord has valuation $-3$. In its square minus
$1+x_9+x_{10}$ the second term is integral, so $v_{13}(x(19P))=-6$.
The double pole of $x$ gives $v_{13}(t(19P))=3$, hence $d_{13}=2$.
Proposition~\ref{indexprop} and Theorem~\ref{detected} finish
the proof.
\end{proof}

One may separate the local argument from the global data.
The calculation of $P\notin13E(\QQ)$ and of $t(19P)$ already
produces a Kummer class of exact order $13^{\min(a,2)}$ in
$\selz_a$ by taking $13^{a-\min(a,2)}P$. In fact this point is
locally divisible by $13^a$ and has the asserted order modulo
$13^a E(\QQ)$, since $E(\QQ)[13]=0$. The global inputs in the
proof determine that there are no other generators.

\section{Conditional counts of primes in the comparison}\label{primecount}
We state the exact inputs from the companion paper \cite{comp} in
order to separate the dependence on heights. Let $P\in E(\QQ)$
be of infinite order, $H=\widehat h_E(P)$ in the normalization
$\widehat h_E=\tfrac12 h(x)+O_E(1)$ and
$n_p=\ord(\ov P)$. For a fixed number field $L$, the hypothesis
$abc_L$ is the inequality
\[
 (1-\epsilon)h(z)\le
 \frac1{[L:\QQ]}\sum_{\mathfrak q}\log\Norm\mathfrak q
  +O_{L,\epsilon}(1) \quad (z\in L\setminus\{0,1\})
\]
for each $\epsilon>0$, with the sum over the distinct finite
primes at which $z$ meets one of $0,1,\infty$ on the projective
line. The estimates used below are as follows.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Under $abc_{\QQ}$, the integer-multiple estimate in
\cite[Section~6]{comp} gives $\gg_{E,P}\sqrt{\log X}$ good
primes $p\le X$ satisfying \eqref{nw}, $n_p>1$ and $p\nmid n_p$.
\item If $E$ has complex multiplication by an order of
discriminant $\Delta$ in an imaginary quadratic field $K$,
then under $abc_K$ the squarefree-order estimate of
\cite[Theorems~1.1 and 1.2]{comp} gives $\gg_{E,P}\log X$
split primes $p\le X$ with these properties and $n_p$ squarefree,
coprime to $\Delta$ and at most $(\log X)/(3H)$.
\end{enumerate}
\begin{corollary}\label{conditionalcount}
For a fixed point $P$ as above the direct sum formula in
Theorem~\ref{all} holds simultaneously at all pairs of levels for
$\gg_{E,P}\sqrt{\log X}$ primes up to $X$ under $abc_{\QQ}$.
For a CM curve it holds for $\gg_{E,P}\log X$ split primes up
to $X$ under $abc_K$. If $r=1$ and $\sha$ is finite the groups
$\A_{m,a}$ vanish simultaneously for the primes counted, after
excluding the finitely many prime divisors of $\#\sha$.
\end{corollary}
\begin{proof}[Proof of Corollary~\ref{conditionalcount}]
In case (ii) restrict the logarithmic mass estimate to $p\nmid n_p$.
For either estimate discard $p<7$ and the finitely many primes
excluded by the local condition at bad reduction in Hypothesis~\ref{good}.
Since $n_p\mid N_p$, Hasse's bound gives
\[
       1<n_p\le N_p\le p+1+2\sqrt p<2p.
\]
If $p\mid N_p$, then $N_p=p$ and $n_p=p$, contradicting $p\nmid n_p$.
Thus every remaining prime satisfies Hypothesis~\ref{good} and
\eqref{nw}. Theorem~\ref{all} applies without any further exclusion
depending on $m$ or $a$. For $r=1$ the free term has rank zero.
If $\sha$ is finite and $p\nmid\#\sha$, the other summand vanishes
for all $a$. Deleting finitely many primes changes each counting
function by $O_E(1)$.
\end{proof}

\section{Number fields and unrestricted bad reduction}\label{generalfield}

Let $F$ now be any number field, $E/F$ an elliptic curve and $p\ge5$.
In this section write $F_m=F(E[p^m])$, $G_m=\gal(F_m/F)$ and
$\A_{m,a}(F)=\homg_{G_m}(\cl(F_m),M_a)$.
Use the following condition only at places above $p$.
\begin{equation}\tag{S}\label{localscalar}
 \text{For every $v\mid p$ the image on $E[p]$ of $\Gamma_{F_v}$
 contains a scalar different from $1$.}
\end{equation}
Here a scalar is an invertible scalar matrix.
There is no condition on the torsion of $E(F_v)$ at bad places
away from $p$.

\begin{lemma}\label{fieldscalar}
Condition~\eqref{localscalar} holds if $p$ is unramified in $F$
and $E$ has good reduction with $p\nmid\#\widetilde E(k_v)$ at
each $v\mid p$, where $k_v$ is the residue field.
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{fieldscalar}]
In the ordinary case the unramified quotient character at a
Frobenius of $k_v$ has value $b\ne 1$, since otherwise the
geometric $p$-torsion in the special fibre is rational. Inertia
still surjects under the cyclotomic character, by unramifiedness
of $F_v/\QQ_p$. The diagonal adjustment and the $p$-th power
in Lemma~\ref{scalar} therefore work over $F_v$.
In the supersingular case $p$ is still a uniformizer and the
same formal series has first unit coefficient in degree $p^2$.
The parameter has valuation $1/(p^2-1)$, so the determinant
kernel again has even order and contains $-I$.
\end{proof}

Let $S$ be the set of places $v\nmid p$ of multiplicative
reduction, including nonsplit multiplicative reduction. Normalize
$v$ by $v(F_v^\times)=\ZZ$. For $v\in S$ put
\[
 n_v=-v(j(E)),\qquad d_v=v_p(n_v),\qquad
 d=\max(\{0\}\cup\{d_v:v\in S\}),
\]
\[
 t_v(m,a)=\min\{a,\max\{0,a+d_v-m\}\}.
\]
The map $\partial_v$ denotes restriction to inertia
$I_v\subset\Gamma_{F_v}$, after localization when applied to a
global class. Write $\mathcal L_{m,a}$ for the classes in
$H^1(F,M_a)$ which satisfy the following local conditions.
\begin{enumerate}[label=\textup{(\roman*)}]
\item At $v\mid p$ the class is zero.
\item Away from $p$ and $S$ it belongs to the Kummer subgroup.
\item At $v\in S$ it satisfies
\[
  \partial_v(c)\in p^{t_v(m,a)}H^1(I_v,M_a).
\]
\end{enumerate}
The multiplication in (iii) takes place in the full inertia
cohomology group, before any Frobenius invariants are taken.

\begin{theorem}\label{fieldcomparison}
Under~\eqref{localscalar}, restriction gives, for all $m\ge a\ge1$,
\[
      \mathcal L_{m,a}\ \simeq\ \A_{m,a}(F).
\]
Pullback by ideal norm corresponds to the inclusions
$\mathcal L_{m,a}\subseteq\mathcal L_{m',a}$ for $m'\ge m$.
For $m\ge a+d$ the common group is the Selmer group strict
above $p$ and with no condition at $S$. For any $m\ge a$, the
quotient by the image from level $m$ at a higher level $m'$
is killed by
\[
     p^{\max(\{0\}\cup\{t_v(m,a)-t_v(m',a):v\in S\})}.
\]
In particular each successive quotient is killed by $p$.
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{fieldcomparison}]
\emph{Restriction.}
Powering a lift of the scalar as in Lemma~\ref{scalar} supplies
a scalar at level $m$ in every decomposition group above $p$.
One of them suffices for the global cohomology vanishing in
Corollary~\ref{vanish}. The proof of Proposition~\ref{strict}
now gives the global restriction isomorphism, condition (i),
and the Kummer condition at every good place away from $p$.
At additive places away from $p$ the formal subgroup is pro-$\ell$
for the residue characteristic $\ell$, the nonsingular reduction
is additive and the component group has order at most four,
by the reduction classification \cite[Ch.~VII, Theorem~6.1]{AEC}.
Thus $E(F_v)[p]=0$ and local duality gives zero $H^1$ as before.
The archimedean groups pose no restriction. It remains to compute
the inverse image of the unramified condition at each $v\in S$.

\emph{Inertia on division points.}
After at most an unramified quadratic extension the curve has
Tate parameter $q_v$ of valuation $n_v$, by Tate uniformization
\cite[Appendix~C, \S14]{AEC}. This extension does not change
inertia. Use compatible bases given by $p$-power roots of unity
and roots of $q_v$. All $p$-power roots of a unit and all
$p$-power roots of unity lie in the maximal unramified extension,
by Hensel lifting. If $\pi$ is a uniformizer, the coherent roots
of $\pi$ give a surjection $I_v\to\ZZ_p$ after choosing the
roots of unity. This follows from the Eisenstein equations
$X^{p^j}-\pi$ over the unramified extension. It is the $p$-part
of tame inertia. Its kernel has only finite quotients of order
prime to $p$, by the description of tame inertia and the pro-$\ell$
property of wild inertia \cite{NSW}. It acts trivially on the
Tate module. With a generator $\tau$ of this procyclic quotient
the action is
\[
 U=1+n_v J,\qquad J=\begin{pmatrix}0&1\\0&0\end{pmatrix}.
\]
Indeed a $p^j$-th root of $q_v$ changes by the $n_v$-th power
of the root of unity occurring for $\pi$. Consequently the inertia
of a completion of $F_m$ maps to exactly $p^h\ZZ_p$, where
$h=\max(0,m-d_v)$. Membership in this inertia subgroup is
equivalent to trivial action on $M_m$ for an element of $I_v$.

\emph{Restriction of an arbitrary cocycle.}
The prime-to-$p$ kernel above contributes no homomorphisms to $M_a$.
Thus evaluation on $\tau$ identifies
\[
 H^1(I_v,M_a)=M_a/(U-1)M_a.
\]
To see surjectivity, a prescribed value $x$ on $\tau$ determines
a cocycle on integer powers by summation. It factors through a
finite cyclic quotient of order $p^k$ for $k\ge a$, because
$U^{p^k}=1$ on $M_a$ and the corresponding sum operator vanishes
on $M_a$. The coboundaries have values $(U-1)y$.
In the subgroup generated topologically by $\tau^{p^h}$ the
action on $M_a$ is trivial, since $h+d_v\ge a$. The restricted
value is
\[
 \sum_{j=0}^{p^h-1} U^j x
  =p^h\left(1+\frac{p^h-1}{2} n_vJ\right)x.
\]
The parenthesis is invertible since $J^2=0$ and $p$ is odd.
The value vanishes exactly for
$x\in p^{\max(0,a-h)}M_a$. The exponent here is $t_v(m,a)$
and never exceeds $d_v$, so $(U-1)M_a$ is contained in this
submodule. The condition descends to the stated divisibility
in (iii), independently of the generator or the splitting field.
This proves the asserted identification.

\emph{Change of level.}
Compatibility of reciprocity with norms gives inclusions as in
Proposition~\ref{strict}. Once $m\ge a+d$, all exponents
$t_v$ vanish. Multiplying a class at level $m'$ by the largest
of the required powers of $p$ puts it in the group for level $m$,
since (i) and (ii) are submodule conditions. This proves the
annihilation bound. It need not yield a minimal stabilization level.
\end{proof}

\begin{corollary}\label{components}
For a local Kummer class of a point $Q\in E(F_v)$ at $v\in S$,
condition (iii) is equivalent to divisibility by $p^{t_v(m,a)}$
of the component of $Q$ in the geometric group $\ZZ/n_v\ZZ$.
It holds automatically in the nonsplit case.
\end{corollary}
\begin{proof}[Proof of Corollary~\ref{components}]
Over the unramified splitting field represent $Q$ by
$u\bmod q_v^\ZZ$. The geometric component is $v(u)\bmod n_v$.
The Kummer cocycle of a $p^a$-th root of $u$ has inertia value
$v(u)e_1$ in the preceding basis, since its unit factor contributes
nothing. Changing $u$ by $q_v$ adds $n_v e_1$, a coboundary.
Now $t_v(m,a)\le d_v$ gives exactly the asserted test. In the
nonsplit case Frobenius acts by negation on the components, so
the component of a rational local point is killed by two.
\end{proof}

\subsection{The localization matrix over the base field}
Put $D=[F:\QQ]$, $r_F=\operatorname{rank}E(F)$ and
\[
 \sha^S(F)=\ker\left(H^1(F,E)\longrightarrow
                \prod_{v\notin S}H^1(F_v,E)\right).
\]
The group here allows nonzero localizations at $S$.
Write $L$ for the localization map on $p$-adic completions
\[
 \ZZ_p^{r_F}\simeq E(F)^{\wedge}_p\longrightarrow
      \prod_{v\mid p} E(F_v)^{\wedge}_p\simeq \ZZ_p^D.
\]
These identifications use~\eqref{localscalar}, which excludes
$p$-torsion at $v\mid p$ and hence globally. Indeed each local
group contains a finite-index open subgroup identified under the
formal logarithm with a sufficiently deep ideal in $F_v$.
The pro-$p$ completion therefore has rank $[F_v:\QQ_p]$
and is torsion free. For the last assertion, choose such a subgroup
$U$ and take the preimage of the $p$-primary part of $E(F_v)/U$.
This preimage is pro-$p$, has index prime to $p$ and has no
$p$-torsion. Its inclusion induces an isomorphism on completions.

Let $p^{e_1},\ldots,p^{e_s}$ be the nonzero Smith entries of $L$
over $\ZZ_p$, written up to units. Write $L_a=L\bmod p^a$.

\begin{corollary}\label{fieldindex}
Under~\eqref{localscalar} and for $m\ge a+d$ there is a map
$\delta_a^S:\sha^S(F)[p^a]\to\coker L_a$ and an exact sequence
\[
 0\longrightarrow R_a^{r_F-s}\oplus
   \bigoplus_{j=1}^s R_{\min(a,e_j)}
 \longrightarrow \A_{m,a}(F)\longrightarrow
 \ker\delta_a^S\longrightarrow0 .
\]
In particular, surjectivity of $L_1$ gives a noncanonical
decomposition
\[
     \A_{m,a}(F)\simeq
     R_a^{r_F-D}\oplus\sha^S(F)[p^a].
\]
If $E[p]$ is absolutely irreducible over $F$, then
\[
 v_p(\#\cl(F_m))\ge 2a(r_F-s)+
                        2\sum_{j=1}^{s}\min(a,e_j).
\]
\end{corollary}
\begin{proof}[Proof of Corollary~\ref{fieldindex}]
Impose Kummer conditions away from $S$ and no conditions at $S$,
temporarily allowing Kummer classes above $p$. The global Kummer
sequence yields a surjection of this group onto $\sha^S(F)[p^a]$
with kernel $E(F)/p^aE(F)$. In fact any global lift of a class
trivial at $v\notin S$ lies in the local Kummer image there.
Localizing a lift above $p$ modulo $\im L_a$ defines $\delta_a^S$.
Its kernel consists precisely of classes admitting a lift strict
above $p$. Theorem~\ref{fieldcomparison} identifies these lifts
with the equivariant maps. Their Kummer kernel is $\ker L_a$,
whose Smith decomposition is displayed above. When $L_1$ is onto,
$s=D$ and all $e_j=0$. The resulting kernel is free over $R_a$
and the splitting argument in Theorem~\ref{all} applies.
Finally the proof of Theorem~\ref{detected} is unchanged over $F$,
so the order of the displayed kernel contributes at least its
square to the class number.
\end{proof}

For $F=\QQ$ under Hypothesis~\ref{good}, local cohomology
at all $v\in S$ vanishes. In that case the varying conditions
are vacuous even before stabilization, $\sha^S(F)[p^a]=\sha[p^a]$
by local Kummer theory, and the matrix recovers the earlier row.
Without that hypothesis the relaxed group in the formula cannot
simply be replaced by the ordinary Tate--Shafarevich group.

\section{Simultaneous depths and the detected Kummer groups}\label{lattice}

Return to $E/\QQ$ of positive rank $r$. The filtration at a
single prime has a consequence for the heights of $r$ independent
points satisfying depth conditions at many primes. Let
$\Lambda=E(\QQ)/E(\QQ)_{\rm tors}$, with Euclidean norm
$\|P\|=\sqrt{\widehat h_E(P)}$. The regulator $\mathcal R_E$
denotes the square of its covolume in this normalization.
For a finite set $J$ of good primes $p\ge5$ choose arbitrary integers
$a_p\ge1$ and write
\[
 \Lambda(J,\mathbf a)=\{P\in\Lambda:
       [N_p]P\in E_{a_p+1}(\QQ_p)\text{ for every }p\in J\},
\]
where $E_j$ denotes formal depth at least $j$.
All torsion is killed by $[N_p]$ since the formal group is torsion
free. At anomalous primes also define $u_p$ by the logarithm
formula of Section~\ref{index} and $d_p$ by its minimum valuation
on a free basis. These definitions still make sense since $[N_p]$
sends all local points into $E_1$ and kills no point of infinite
order. We do not identify $u_p$ with a local isomorphism there.

\begin{theorem}\label{allminima}
Let $\lambda_1\le\cdots\le\lambda_r$ be the successive minima of
$\Lambda(J,\mathbf a)$. For every $J$ and $\mathbf a$ one has
\begin{align*}
 I&=[\Lambda:\Lambda(J,\mathbf a)]
          =\prod_{p\in J}p^{a_p-\min(a_p,d_p)},\\
 \sqrt{\mathcal R_E}\,I
    &\le\prod_{i=1}^r\lambda_i
            \le r^{r/2}\sqrt{\mathcal R_E}\,I .
\end{align*}
For each $p\in J$ satisfying Hypothesis~\ref{good} put $a=a_p$,
choose any $m\ge a$, and let $K_{m,a}(p)\subseteq\A_{m,a}$ be the
subgroup arising from rational Kummer classes. Then the local
exponent in $I$ is
\[
       a-\min(a,d_p)= ar-v_p(\#K_{m,a}(p)).
\]
If $\sha[p]=0$, one may use all of $\A_{m,a}$ in this identity.
\end{theorem}
\begin{proof}[Proof of Theorem~\ref{allminima}]
The map $P\mapsto u_p(P)\bmod p^{a_p}$ has kernel the specified
local condition and image the ideal generated by $p^{d_p}$.
Its image has the asserted prime-power order. The combined map
onto the product of the images is surjective. Indeed for each
prime choose a preimage separately and take their linear
combination with integer coefficients equal to one at the
corresponding modulus and zero at all the others. This proves the
index formula. The Kummer interpretation follows from the order
of the left term in Proposition~\ref{indexprop}.

For completeness, choose a shortest vector outside the span
of the previously chosen ones at each step. Its length at step
$i$ equals $\lambda_i$, since the lengths are nondecreasing and
among any $i$ independent vectors one escapes that span.
The sublattice they generate has covolume at least that of
$\Lambda(J,\mathbf a)$ and at most the product of their lengths.
This proves the lower bound. In orthonormal coordinates adapted
to the successive spans, the open box
$|x_i|<\lambda_i/\sqrt r$ contains no nonzero lattice vector.
Indeed if $j$ is its last nonzero coordinate, such a vector lies
outside the preceding span and has length strictly less than
$\lambda_j$. The box with all sides halved thus projects
injectively modulo the lattice, since differences lie in the
original box. Its volume $r^{-r/2}\prod_i\lambda_i$ is at most
the covolume $\sqrt{\mathcal R_E}I$.
\end{proof}

\begin{corollary}\label{depthcost}
Fix a nontorsion point $P_0$. Assume the following estimate on
good primes, where $t_p(P_0)$ denotes the formal depth of
$[N_p]P_0$,
\begin{equation}\label{excess}
         \sum_{5\le p\le X}(t_p(P_0)-1)\log p=o(X).
\end{equation}
Then uniformly over all subsets $J$ of these primes and all depth
profiles $\mathbf a$ as above,
\[
    \sum_{i=1}^r\log(1+\lambda_i^2)
             =2\sum_{p\in J}a_p\log p+o(X).
\]
In particular for all such primes and constant $a_p=a$ fixed,
the main term is $2aX$. At the primes of Hypothesis~\ref{good}
the total excess in the Kummer group orders over $p^{a_p(r-1)}$
has logarithm $o(X)$, uniformly in the levels.
\end{corollary}
\begin{proof}[Proof of Corollary~\ref{depthcost}]
Since every minimum is bounded below by the first minimum of
$\Lambda$, replacing $2\log\lambda_i$ by $\log(1+\lambda_i^2)$
costs $O_E(1)$ in total. Theorem~\ref{allminima} therefore reduces
the error to a bounded term plus at most
$2\sum_{p\in J}\min(a_p,d_p)\log p$. This sum is $o(X)$
because $d_p\le v_p(u_p(P_0))=t_p(P_0)-1$.
The prime number theorem gives the fixed-depth assertion.
Finally $\#K_{m,a_p}(p)/p^{a_p(r-1)}=p^{\min(a_p,d_p)}$
at the indicated primes.
\end{proof}

Maciejewski~\cite[Theorem~5.1, equation~(5), and Lemma~2.1]{Mac26}
obtains \eqref{excess} for a fixed $P_0$ under his finite
logarithmic error coefficient hypothesis at an admissible level.
The right hand side there is bounded by a constant times the
logarithm of the least common multiple of the good group orders
through $X$, plus $O_{E,P_0}(1)$. The finitely many omitted primes
are harmless for this fixed point. We keep \eqref{excess} separate
from the fixed-field $abc$ assumptions above. In rank one at
depth two the identity for the index recovers the product of
non-Wieferich primes following \cite[Proposition~5.2]{Mac26}.
For $r>1$ the statement controls the product of all successive
minima. It gives no equality for the first minimum alone.

\section{A global scalar and arbitrary torsion towers}\label{tower}

The scalar hypothesis above $p$ plays two roles. A single global
scalar nontrivial modulo $p$ suffices for exact descent. Local scalars also identify the
descended conditions as zero. We separate these issues and prove
a stabilization statement without local scalar assumptions.
It applies, for example, at anomalous primes of a curve with
surjective residual representation.

In this section only, allow any prime $p$, including $2$.
Let $F$ be a number field and $T$ a nonzero finite free
$\ZZ_p$-module with continuous $\Gamma_F$-action unramified
outside finitely many places. Write $M_a=T/p^aT$ and $F_m$ for
the extension cut out by $M_m$, with group $G_m$ over $F$.
For each finite place $v$ choose an inertia group $I_v$.
At an infinite place put $I_v=\Gamma_{F_v}$. This convention
requires real places upstairs to split, as appropriate for
the ordinary class group. Let
$I_v(\infty)$ be the kernel of its action on $T$, and
$I_v(m)$ the kernel of its action on $M_m$. Define
\[
 \mathcal L_a(\infty)=
 \ker\left(H^1(F,M_a)\longrightarrow
                    \prod_v H^1(I_v(\infty),M_a)\right).
\]
At a place unramified on $T$ this is the ordinary unramified
condition. At other places we keep the displayed condition,
including when $v\mid p$.

\begin{theorem}[Uniform stabilization]\label{uniformtower}
Assume $G_1$ contains a scalar other than the identity on $M_1$.
There is a constant $c\ge0$ depending only on the finitely many
nontrivial images of inertia on $T$ such that for $m\ge a+c$
restriction induces
\[
 \mathcal L_a(\infty)\xrightarrow{\ \sim\ }
          \homg_{G_m}(\cl(F_m),M_a).
\]
For all $m'\ge m\ge a$, norm pullback between these Hom groups
is injective. Its cokernel is killed by
$p^{\min(m'-m,\max(0,a+c-m))}$ for every $m\ge a$.
In particular the statement applies to the Tate module of any
abelian variety over $F$ satisfying the residual scalar condition.
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{uniformtower}]
The lifting argument of Lemma~\ref{scalar} works in any dimension,
as does the central cyclic subgroup argument of
Corollary~\ref{vanish}. Applying inflation--restriction to $F_m/F$
and then global reciprocity as in Proposition~\ref{strict} gives,
for every $m\ge a$, the precise subgroup of $H^1(F,M_a)$
whose cocycles vanish on each $I_v(m)$. Indeed these are exactly
the upstairs inertia groups at the chosen places. Equivariance
handles every conjugate. The residual scalar hypothesis implies $p$ is odd. We include
the infinite places to use the same inertia argument below
without this hypothesis.
The compatibility with norm pullback identifies the transition
with inclusion of these subgroups. An abelian variety has good
reduction outside finitely many places and its $p$-power torsion
is unramified at good places of residue characteristic different
from $p$, by the finite \'etale multiplication kernels there.

Fix a nontrivial local image $J$ of inertia and put
$J_k=J\cap(1+p^k\operatorname{End}(T))$ for $k\ge1$.
Put $k_0=1$ for odd $p$ and $k_0=2$ for $p=2$.
The image $V_k$ of $J_k$ under $1+p^k B\mapsto B\bmod p$
is a vector subspace of $\operatorname{End}(M_1)$. Taking
$p$-th powers proves $V_k\subseteq V_{k+1}$, since
$(1+p^kB)^p\equiv1+p^{k+1}B\bmod p^{k+2}$ for $k\ge k_0$.
Consequently these spaces are constant from some $c_v\ge k_0$
onwards. Take $c$ to be the maximum of these $c_v$, or zero
if all inertia images are trivial.

For $k\ge c_v$ the group $J_{k+1}$ is topologically generated
by $p$-th powers from $J_k$. In fact any element of $J_{k+1}$
is congruent to such a power modulo $J_{k+2}$ by equality of the
two spaces. Correct the difference by a $p$-th power from $J_{k+1}$
and continue. All correcting elements are powers from $J_k$, and
the errors tend to the identity. More generally $J_{k+a}$ is
topologically generated by $p^a$-th powers from $J_k$, by the same
argument comparing $V_j$ and $V_{j+a}$ for $j\ge k$.

A cocycle vanishing on $I_v(\infty)$ descends on inertia to
a continuous cocycle $z:J\to M_a$, since $J$ is the compact
quotient by that kernel. For $g\in J_k$, $k\ge1$, the identity
\[
 z(g^{p^a})=\sum_{i=0}^{p^a-1} g^i z(g),\qquad
 \sum_{i=0}^{p^a-1}g^i=
 \sum_{j=1}^{p^a}\binom{p^a}{j}(g-1)^{j-1}
\]
shows that the left side vanishes. Indeed each matrix summand
is divisible by $p^{a-v_p(j)+j-1}$, hence by $p^a$.
Continuity therefore gives vanishing on $J_{c_v+a}$. This proves
the claimed equality. At an intermediate level $m\ge a$
the restriction to $J_m$ of every such cocycle is an additive
homomorphism, since $J_m$ acts trivially on $M_a$. If it vanishes
on $J_{m+1}$ its values on $J_m$ are killed by $p$, since
$g^p\in J_{m+1}$ for every $g\in J_m$ even below $k_0$.
Successive application until $m'$ or stabilization gives the
asserted exponent. The proof supplies an existence bound for $c$.
Equality of just two adjacent $V_k$ need not certify stabilization
of the entire sequence.
\end{proof}

\subsection{A uniform order formula without residual restrictions}
Let $F_\infty=\bigcup_m F_m$, $G=\gal(F_\infty/F)$ and
$N=\Gamma_{F_\infty}$. Put $W=T\otimes_{\ZZ_p}(\QQ_p/\ZZ_p)$,
so that $W[p^a]=M_a$ via division by $p^a$. Define
\[
 \mathcal U=\{f\in\homg_{\rm cont}(N,W)^G:
              f(I_v(\infty))=0\text{ for every }v\}.
\]
Conjugation on the abelianization of $N$ defines the action on
the source. With its discrete topology $\mathcal U$ is a torsion
$p$-group since every continuous map here has finite image.

\begin{theorem}[Bounded control]\label{growth}
Suppose only that $G$ contains a scalar $\lambda\ne1$ on $T$,
possibly congruent to one modulo $p$. Write $b=v_p(\lambda-1)$.
For all $m\ge a\ge1$ the natural restriction
\[
 \homg_{G_m}(\cl(F_m),M_a)\longrightarrow\mathcal U[p^a]
\]
has kernel and cokernel of bounded order, independently of $m,a$.
They are killed by $p^b$ and
$p^{b+\max(0,a+c-m)}$, respectively, with $c$ as in
the proof of Theorem~\ref{uniformtower}
(using $k_0=2$ at $p=2$). The Pontryagin dual of
$\mathcal U$ is finitely generated over $\ZZ_p$. Denote its
rank by $r_\infty$. Uniformly in $m\ge a$,
\[
 v_p\!\left(\#\homg_{G_m}(\cl(F_m),M_a)\right)
                       =r_\infty a+O_{F,T}(1).
\]
In particular this holds for every positive-dimensional abelian
variety over a number field, with $T$ its Tate module at any
prime, without assumptions on reduction or residual image.
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{growth}]
We use that $G$ is a compact $p$-adic Lie group as a closed
subgroup of a general linear group over $\ZZ_p$. Its open
pro-$p$ subgroups have uniformly bounded generator rank and
$H^2(G,M_1)$ is finite. For the former one can apply the finite
rank criterion to the open pro-$p$ kernel of reduction in $G$
and allow the bounded index. For the latter take an open normal
uniform subgroup acting trivially on $M_1$. Its mod-$p$
cohomology is the exterior algebra on its finite-dimensional
first cohomology by Lazard's theorem. The spectral sequence for
the finite quotient gives finiteness for $G$ as well. See for
instance~\cite[\S\S19, 25]{LazNotes}.

First $\mathcal U[p]$ is finite. The obstruction to lifting
one of its elements to $H^1(F,M_1)$ lies in $H^2(G,M_1)$
by inflation--restriction. A lift is unramified outside a
fixed finite set, since $I_v=I_v(\infty)$ whenever $T$ is
unramified at $v$. There are only finitely many such classes.
Indeed a cocycle and the residual action give a homomorphism to
the fixed finite group $M_1\rtimes G_1$. The fields cut out by
these homomorphisms have bounded degree and are unramified
outside this set, so Hermite--Minkowski finiteness applies.
Each field allows only finitely many homomorphisms.
Finite $p$-torsion implies that the compact dual of $\mathcal U$
is finitely generated over $\ZZ_p$. To see this, lift a basis
modulo $p$ and quotient by the closed module it generates.
The resulting compact pro-$p$ group is equal to its own multiple
by $p$, so all its finite quotients are trivial.

Via class field theory the map in the theorem restricts
homomorphisms on $\Gamma_{F_m}$ to $N$. A homomorphism in the
kernel descends to the open pro-$p$ subgroup
$G(m)=\ker(G\to G_m)$. The scalar $\lambda$ centralizes
$G(m)$ and acts by $\lambda$ on $M_a$. Equivariance therefore
forces all values into $M_a[p^b]$. The bounded generator rank
gives the uniform bound on the kernel.

Conversely take $f\in\mathcal U[p^a]$. On $H^2(G,M_a)$ the
action of a central element by conjugation on the arguments and
its given action on the coefficients is the identity. This is
the usual inner action on cohomology, obtained also by passing
to finite quotients for continuous cochains. For $\lambda$ it
is scalar multiplication, so $p^b$ kills this group. Thus
$p^bf$ is the restriction of a global cocycle $z$. This cocycle
vanishes on every $I_v(\infty)$. The inertia calculation of
Theorem~\ref{uniformtower}, which used no scalar, shows that
$p^{\max(0,a+c-m)}z$ vanishes on $I_v(m)$. Indeed for
$m\ge c$ use the successive multiplier $p$ from level $a+c$
down to $m$ if needed. For $m<c$ the asserted power already
kills the coefficients. Restricting to $\Gamma_{F_m}$ thus
gives the required unramified homomorphism and proves the
cokernel exponent bound. Since the dual of $\mathcal U$ is
finitely generated, $\mathcal U[p^a]$ has bounded generator
number and order $p^{r_\infty a+O(1)}$, by the structure
theorem over $\ZZ_p$. This bounds the order of the cokernel
and gives the formula.

Finally, for an abelian variety the Lie algebra of $G$ contains
the scalar line by Bogomolov's theorem~\cite[Theorem~4.1]{Bog}.
Exponentiation on a sufficiently small neighbourhood of zero
gives the required nontrivial scalar in $G$.
\end{proof}

Thus $r_\infty$ measures a fixed group of equivariant maps at
infinite level. The formula does not assert the same growth for
the full class number. With a nontrivial residual scalar one
can take $b=0$ by the lifting argument and compactness (the sets of lifts congruent to the same residual scalar and scalar modulo $p^m$ are nested, closed and nonempty), giving
an exact identification with $\mathcal U[p^a]$ once $m\ge a+c$.

\subsection{Growth of the detected quotient}

Continue under the scalar hypothesis of Theorem~\ref{growth}.
Put $V=T\otimes\QQ_p$, $h=\dim_{\QQ_p} V$, $C_m=\cl(F_m)$,
$\A_{m,a}(T)=\homg_{G_m}(C_m,M_a)$ and
\[
 B_{m,a}(T)=C_m\big/\bigcap_{f\in\A_{m,a}(T)}\ker f.
\]
The Tate module $T_p\mathcal U=\varprojlim_a\mathcal U[p^a]$,
with transition multiplication by $p$, is free of rank $r_\infty$.
Its elements are exactly the continuous $G$-equivariant maps
$N\to T$ vanishing on all $I_v(\infty)$, by taking compatible
reductions. Choose a basis $f_1,\ldots,f_{r_\infty}$ and set
\[
 Y=(f_1,\ldots,f_{r_\infty})(N)\ \subseteq T^{r_\infty},
 \qquad Y_0=Y\otimes\QQ_p,\qquad s_\infty=\dim_{\QQ_p}Y_0.
\]
The image is a compact additive group, hence a closed
$\ZZ_p$-submodule, and is $G$-stable. A change of basis acts
by a lattice automorphism on the target. If $r_\infty=0$
take $Y=0$.

\begin{theorem}[Two growth rates]\label{secondrate}
With the above notation, uniformly in $m\ge a\ge1$,
\[
 v_p(\# B_{m,a}(T))=s_\infty a+O_{F,T}(1),\qquad
 r_\infty/h\le s_\infty\le h r_\infty .
\]
In fact the elementary divisors of $B_{m,a}(T)$ consist of
$s_\infty$ factors with exponents $a+O_{F,T}(1)$ and a group
of bounded order, for sufficiently large $a$. No semisimplicity
is required for these statements. Moreover
\[
 \homg_G(Y_0,V)\simeq T_p\mathcal U\otimes\QQ_p.
\]
In particular, if $V$ is irreducible over $\QQ_p$ and
$e=\dim_{\QQ_p}\operatorname{End}_G(V)$, then
$s_\infty=h r_\infty/e$.
\end{theorem}
\begin{proof}[Proof of Theorem~\ref{secondrate}]
Choose a basis of $T$ and let $D_{m,a}$ be the subgroup of
$\homg(C_m,R_a)$ generated by all coordinates of all maps in
$\A_{m,a}(T)$. Its annihilator in $C_m$ is precisely the
intersection defining $B_{m,a}(T)$. Embed $R_a$ in
$\QQ_p/\ZZ_p$ by division by $p^a$. By finite abelian duality,
$D_{m,a}$ is the full dual of $B_{m,a}(T)$, with the same
elementary divisors.

By reciprocity regard $D_{m,a}$ as characters on $\Gamma_{F_m}$.
Restriction to $N$ has bounded kernel. Indeed, for a lift
$\gamma\in\Gamma_F$ of the scalar $\lambda$ and any such character
$\eta$ we have
\[
 \eta(\gamma x\gamma^{-1})=\lambda\eta(x)
                    \qquad (x\in\Gamma_{F_m})
\]
by equivariance before taking coordinates. A character zero on
$N$ factors through $G(m)$, where this conjugation is trivial.
Its values are therefore killed by $p^b$. The uniform generator
bound on $G(m)$ proves the assertion. The image has bounded
index in the group $D_a^\infty$ generated by all coordinates
of $\mathcal U[p^a]$ on $N$. Indeed the map taking $h$ maps to
the sum of their respective coordinates is surjective onto the
coordinate group. The cokernel on coordinate groups is therefore
a quotient of $h$ copies of the cokernel in Theorem~\ref{growth}.

The structure theorem for the compact dual gives a decomposition
of $\mathcal U$ into its divisible subgroup and a finite group.
The reductions of the $f_i$ generate all the $p^a$-torsion in
the divisible subgroup. Thus the subgroup of $D_a^\infty$
generated by their coordinates has bounded index. It is the
full character group of
\[
 Y/(Y\cap p^a T^{r_\infty}),
\]
pulled back to $N$. Indeed its coordinates separate points of
this finite image, so the assertion again follows by duality.
If the nonzero Smith entries of the inclusion of $Y$ are
$p^{k_1},\ldots,p^{k_{s_\infty}}$, its exponents are
$\max(0,a-k_j)$, omitting zeros. The bounded kernels and
indices give the claimed order.

For the elementary divisor assertion, a homomorphism of finite
abelian $p$-groups with bounded kernel and cokernel induces a map
on their $p^t$ multiples with the same bounds for every $t$.
Thus
\[
 \log_p\#(p^tD_{m,a})=\sum_j\max(0,a-t-k_j)+O(1)
\]
uniformly in $t$. More explicitly, the intersection of the two
bounded-index images inside $D_a^\infty$ contains $p^L$ times
the Smith group above, for some fixed $L$. It follows by lifting
generators, or comparing the ranks of $p^{t-1}D_{m,a}/p^tD_{m,a}$,
that $D_{m,a}$ has at least $s_\infty$ cyclic factors of exponent
at least $a-L-\max_j k_j$ for large $a$. Indeed a subgroup of
a quotient cannot have more factors of exponent at least $t$
than the original group, as seen by counting generators of its
$p^{t-1}$ multiple. The order formula bounds the remaining
factors in total. If $s_\infty=0$ the order formula suffices.

Precomposition with $N\to Y$ embeds $\homg_G(Y_0,V)$ in
$T_p\mathcal U\otimes\QQ_p$, since a fixed power of $p$ clears
denominators on $Y$. It is onto since the coordinate projections
give the chosen basis. This proves $r_\infty\le h s_\infty$,
and the opposite estimate follows from $Y_0\subseteq V^{r_\infty}$.
For irreducible $V$ this last module is semisimple and its
submodule $Y_0$ is a sum of, say, $q$ copies of $V$.
Then $r_\infty=qe$ and $s_\infty=qh$.
\end{proof}

For a semisimple $V=\bigoplus_j V_j^{n_j}$ with distinct
irreducible types, write $Y_0=\bigoplus_j V_j^{q_j}$, allowing
$q_j=0$. Schur's lemma gives
\[
 r_\infty=\sum_j q_j n_j\dim_{\QQ_p}\operatorname{End}_G(V_j),
 \qquad s_\infty=\sum_j q_j\dim_{\QQ_p}V_j.
\]
The Tate module of an abelian variety over a number field is
semisimple after tensoring with $\QQ_p$ by Faltings'
theorem~\cite{Faltings}. No such assertion about its reduction
modulo $p$ is being made.

\begin{corollary}[Eventual exact orders]\label{affine}
If there is a nonidentity residual scalar, then for some integers
$u_0,v_0$ and every sufficiently large $a$, uniformly in
$m\ge a+c$,
\[
 v_p(\#\A_{m,a}(T))=r_\infty a+u_0,\qquad
 v_p(\#B_{m,a}(T))=s_\infty a+v_0.
\]
\end{corollary}
\begin{proof}[Proof of Corollary~\ref{affine}]
Here $b=0$ and restriction identifies $\A_{m,a}(T)$ with
$\mathcal U[p^a]$. Choose a splitting of $\mathcal U$ into its
divisible subgroup and a finite summand $H$. The first formula
holds with $u_0=v_p(\#H)$ once $p^a H=0$.
Likewise $D_{m,a}\to D_a^\infty$ in the last proof has zero
kernel and is onto. Embed the coordinate values in
$\QQ_p/\ZZ_p$ as before. For $a$ in this range,
$D_a^\infty=D_a^Y+E_H$, where $E_H$ is the fixed finite group
generated by the coordinates of $H$ and $D_a^Y$ is generated
by the coordinates of the $f_i$ reduced modulo $p^a$ and then
divided by $p^a$. The $D_a^Y$ increase with $a$ since each
generator is $p$ times its counterpart at the next level.
Thus $E_H\cap D_a^Y$ eventually equals a fixed subgroup $E_0$.
The Smith exponents of the proof of Theorem~\ref{secondrate} give
$v_0=v_p([E_H:E_0])-\sum_j k_j$. This argument gives no
threshold uniform in $T$.
\end{proof}

\subsection{Identifying the first slope over the base field}

Let $T=T_p A$ for an abelian variety $A/F$ of dimension $g>0$,
so $W=A[p^\infty]$. Write
\[
 R(A/F)=\ker\left(H^1(F,W)\longrightarrow
                            \prod_v H^1(F_v,W)\right).
\]
We use the term fine Selmer group for this everywhere locally
trivial group. Write $s_p$ for the rank of the map on $p$-adic
completions $A(F)^\wedge_p\to\prod_{v\mid p}A(F_v)^\wedge_p$.
Coranks below are ranks of Pontryagin duals over $\ZZ_p$.

\begin{theorem}[Fine Selmer description]\label{fine}
Suppose $H^1(D_v,V)=0$ for each $v\mid p$, where $D_v$ is
the image of $\Gamma_{F_v}$ on $T$ and the cochains are
continuous for the $p$-adic topology of $V$. Then
$R(A/F)\to\mathcal U$ has finite kernel and cokernel. In particular
\[
 r_\infty=\operatorname{corank}R(A/F).
\]
This holds for every elliptic curve and every prime, and also
for every abelian variety with potentially good reduction at
all places above $p$. If moreover the $p$-primary part of the
Tate--Shafarevich group is finite, then
$r_\infty=\operatorname{rank}A(F)-s_p$.
\end{theorem}
\begin{proof}[Proof of Theorem~\ref{fine}]
Let $L$ consist of classes in $H^1(F,W)$ restricting to zero
on every $I_v(\infty)$. Inflation--restriction gives a map
$L\to\mathcal U$ with kernel $H^1(G,W)$ and cokernel contained
in $H^2(G,W)$, since every lift automatically has the required
inertia restrictions. Both cohomology groups are killed by
$p^b$ by the scalar argument of Theorem~\ref{growth}. They are
finite, since for $b>0$ each is a quotient of the corresponding
group with coefficients $M_b$ by the long exact sequence of
multiplication by $p^b$ on $W$. Finiteness for $M_b$ follows
from the same uniform subgroup argument as for $M_1$, or by
induction using the filtration by $M_1$.

We show that $L/R(A/F)$ is finite. At good finite places
$v\nmid p$ classes in $L$ are unramified. The group of such
local classes is zero, since Frobenius minus one is surjective
on $W$. Indeed its kernel is the finite $p$-primary torsion of
the reduction over the residue field, so the endomorphism is
invertible on $V$ and surjective on $V/T$. At bad $v\nmid p$
the entire group $H^1(F_v,W)$ is finite. The local Kummer
sequence in the direct limit identifies it with
$H^1(F_v,A)[p^\infty]$ since $A(F_v)$ has an open pro-$\ell$
subgroup for the residue characteristic $\ell\ne p$.
Local Tate duality identifies the dual with the finite $p$-adic
completion of the local points of the dual abelian variety.
At infinity the local groups are finite as well, being killed by
two and, for $p=2$, quotients of cohomology with coefficients $M_1$.

At $v\mid p$ put $N_v=\ker(\Gamma_{F_v}\to D_v)$. Restriction
to $N_v$ sends a class in $L$ to an equivariant homomorphism
which factors through $N_v/(N_v\cap I_v)$. This last group
embeds in the absolute Galois group of the finite residue field.
It is procyclic, with trivial conjugation action by $\Gamma_{F_v}$.
Hence all values lie in $W^{D_v}=A(F_v)[p^\infty]$, a finite
group by the existence of a torsion-free open subgroup.
The possible restrictions thus form a finite group.

The kernel of this local restriction is $H^1(D_v,W)$, finite
by rational vanishing. For detail, its $p$-torsion is finite
by the sequence of multiplication by $p$ and finite topological
generation of $D_v$. If the group were infinite it would
contain a copy of $\QQ_p/\ZZ_p$ by the compact dual argument
of Theorem~\ref{growth}. Choose classes $z_j$ of exact order
$p^j$ with $p z_{j+1}=z_j$. They admit continuous cocycle
representatives satisfying these equalities on the nose.
Indeed at each step the difference is a coboundary and its
defining point in $W$ can be divided by $p$. The resulting
compatible cocycles have values in $\varprojlim_{[p]}W\simeq V$,
via $x\mapsto(p^{-j}x\bmod T)_{j\ge1}$. This is a topological
isomorphism by completeness of the lattice, since the conditions
on finitely many coordinates give precisely congruence
neighbourhoods. Rational vanishing makes this cocycle a
coboundary. Projecting to each coordinate contradicts the choice
of $z_j$. This finishes the local argument. Only finitely many
places contribute, proving the comparison.

Coates, Sujatha and Wintenberger~\cite[Corollary~1.2 and
Theorem~5.1]{CSW} supply the required vanishing for potentially
good reduction and for elliptic curves with nonintegral
$j$-invariant, respectively. Their rational vanishing
statements require no exclusion of elements of order $p$.
The additional hypotheses for Euler characteristics are not
used. Their discussion of products of Tate curves shows why
this local vanishing cannot simply be assumed for all abelian
varieties.

Finally the global Kummer sequence embeds
$A(F)\otimes(\QQ_p/\ZZ_p)$ into $H^1(F,W)$. Its intersection
with $R(A/F)$ is the kernel of localization of tensor products
by the local Kummer injections. Away from $p$ the local tensor
products vanish, including at real places where the identity
component is divisible and the component group is finite.
Above $p$ the formal logarithm identifies an open subgroup
with a full lattice in the local Lie algebra. Thus the kernel
has corank $\operatorname{rank}A(F)-s_p$ by Smith form,
as finite torsion disappears from the tensor products.
The remaining quotient of $R(A/F)$ injects into the $p$-primary
Tate--Shafarevich group by the same Kummer sequence. Finiteness
of this last group proves the final equality.
\end{proof}

\begin{corollary}[Class-number slopes]\label{slopes}
For every $A/F$ as above and every $p$, writing $D=[F:\QQ]$,
\[
 r_\infty\ge \operatorname{rank}A(F)-s_p
            \ge\operatorname{rank}A(F)-gD,\qquad
 v_p(\#\cl(F_m))\ge s_\infty m-O_{F,A,p}(1).
\]
Always $s_\infty\ge r_\infty/(2g)$, with
$s_\infty=2g\,r_\infty$ if $V$ is absolutely irreducible.
For an elliptic curve over $\QQ$ of positive rank $r$ and
finite $p$-primary Tate--Shafarevich group at the chosen $p$, one has, at every
$m\ge a\ge1$,
\[
 v_p(\#\A_{m,a}(T))=(r-1)a+O_{E,p}(1),\qquad
 v_p(\# B_{m,a}(T))=2(r-1)a+O_{E,p}(1).
\]
\end{corollary}
\begin{proof}[Proof of Corollary~\ref{slopes}]
The restriction $R(A/F)\to\mathcal U$ has finite kernel even
without local vanishing. The preceding Kummer argument proves
the first bound since the local ranks total $gD$.
The detected quotient divides the class number in order, so
Theorem~\ref{secondrate} at $a=m$ gives the second bound and
the assertions on $s_\infty$, using Schur's lemma.
For $E/\QQ$, $s_p=1$ in positive rank, because no point of
infinite order can vanish in the local completion. Indeed a
fixed nonzero multiple lies in a torsion-free open formal
subgroup with injective logarithm. Moreover
$\operatorname{End}_{\QQ}(E)=\ZZ$, since endomorphisms act
faithfully on the rational tangent line in characteristic zero
and their scalars are algebraic integers. Faltings'
endomorphism theorem~\cite{Faltings} gives
$\operatorname{End}_G(V)=\QQ_p$. Together with semisimplicity
this implies irreducibility, so Theorems~\ref{growth},
\ref{secondrate} and~\ref{fine} give the two formulas.
\end{proof}

\subsection{Several curves over one compositum}
We first give an application at every prime which needs no
simultaneous residual hypothesis.

\begin{corollary}[Nonisogenous curves]\label{multislope}
Let $E_1,\ldots,E_u$ over $\QQ$ be pairwise nonisogenous over
$\QQ$, of respective ranks $r_i$. For every prime $p$ define
$L_m=\QQ(E_i[p^m]:1\le i\le u)$ and $A=\prod_i E_i$. Then
\[
 v_p(\#\cl(L_m))\ \ge\
  2m\sum_{i=1}^u\max(0,r_i-1)-O_{A,p}(1).
\]
If every $E_i$ has potentially good reduction at $p$ and finite
$p$-primary Tate--Shafarevich group, then
\[
 v_p(\#B_{m,a}(T_p A))=
       2a\sum_{i=1}^u\max(0,r_i-1)+O_{A,p}(1)
             \quad (m\ge a\ge1).
\]
\end{corollary}
\begin{proof}[Proof of Corollary~\ref{multislope}]
The tower of $A$ is exactly $L_m$. By Faltings' theorem applied
to the product, the rational Tate modules of the factors are
pairwise nonisomorphic because the off-diagonal homomorphism
spaces over $\QQ$ vanish. Each is irreducible with endomorphism
algebra $\QQ_p$ as in Corollary~\ref{slopes}. Hence the
semisimple formulas following Theorem~\ref{secondrate} give
$s_\infty=2r_\infty$. The localization matrix of the product is
block diagonal, with one block of rank one for each positive
$r_i$ and zero otherwise. Thus
$\operatorname{rank} A(\QQ)-s_p=\sum_i\max(0,r_i-1)$.
Apply Corollary~\ref{slopes}. Under the additional hypotheses
the product acquires good reduction over a common finite local
extension and its Tate--Shafarevich group is the product of those
of the factors. Theorems~\ref{fine} and~\ref{secondrate} now
give the equality. In general we have used only the global
Kummer lower bound for the product.
\end{proof}

There is a further distinction between the tower used to define
the field and the representation detected in the class group.
For a finite family $E_1,\ldots,E_u$ over $F$ take an odd prime
$p$. Assume the simultaneous residual image contains a common
scalar different from the identity and the modules $E_i[p]$
are absolutely irreducible and pairwise nonisomorphic over $F$.
For example, it suffices that the image contain
$\mathrm{SL}_2(\F_p)^u$. This supplies the simultaneous scalar
$-1$, and each factor acts absolutely irreducibly on its own
coordinate and trivially on the others. Indeed the two elementary
unipotents have distinct unique invariant lines even over
$\ov{\F}_p$. Write
$L_m=F(E_i[p^m]:1\le i\le u)$, $D_m=\gal(L_m/F)$, and
$F_{i,m}=F(E_i[p^m])$. For $m\ge a$ set
\[
 A_i=\homg_{\gal(F_{i,m}/F)}
                 (\cl(F_{i,m}),E_i[p^a]),\quad
 A'_i=\homg_{D_m}(\cl(L_m),E_i[p^a]).
\]
\begin{corollary}[Joint detection]\label{joint}
Norm pullback gives $A_i\hookrightarrow A'_i$. If
$A'_i\simeq\bigoplus_j R_{b_{ij}}$, the quotient of
$\cl(L_m)$ detected by all the $A'_i$ together is
$\bigoplus_{i,j} E_i[p^{b_{ij}}]$ as a $D_m$-module. Hence
\[
       \prod_i(\#A_i)^2\ \mid\ \prod_i(\#A'_i)^2
                           \ \mid\ \#\cl(L_m).
\]
For fixed $a$ all the $A'_i$ stabilize by $m=a+c$ for a common
$c$ depending only on the family and $p$.
\end{corollary}
\begin{proof}[Proof of Corollary~\ref{joint}]
The common nonidentity scalar at residual level lifts by powering on
$\bigoplus_i T_p E_i$. The proof of Theorem~\ref{uniformtower}
applies both to a single tower and to the product tower with
coefficients in one summand. The pullback is inclusion between
subgroups of $H^1(F,E_i[p^a])$, since the inertia kernels for
the product are contained in those for the single representation.
This proves the injection and the common stabilization bound.
Apply the joint-image argument of
Theorem~\ref{detected} to generators for every $A'_i$ at once.
A proper image modulo $p$ would give a nonzero map of its quotient
to some $E_i[p]$. All maps from the other types to this one are
zero, so the resulting linear dependence would lie wholly inside
the chosen $A'_i$, a contradiction. Lifting the surjectivity
modulo $p$ as before proves the decomposition and divisibility.
\end{proof}

\begin{corollary}[Joint divisibility for the two isogeny families]\label{r6:isogenies}
Over $F=\QQ$ take any finite subtuple of distinct
members of the separated family of weighted density one
of Article~XIIIa~\cite{jointfamily} and any $p\ge5$.
For $m\ge a\ge1$, suppose that for
some of the curves, Hypothesis~\ref{good} holds with
$r_i=\operatorname{rank}E_i(\QQ)>0$. Then the corresponding factors
alone give
\[
 p^{2a\sum_i(r_i-1)}\mid\#\cl(L_m)
\]
with the sum over the indicated curves.
\end{corollary}
\begin{proof}[Proof of Corollary~\ref{r6:isogenies}]
The common-determinant image in~\cite{jointfamily} contains
$\prod_i\mathrm{SL}_2(\F_p)$ after reduction modulo $p$. This
supplies the common scalar $-1$. Each residual module is absolutely
irreducible, and the $i$th factor acts nontrivially precisely on its
own summand. Thus Corollary~\ref{joint} applies. For every indicated
curve, Proposition~\ref{indexprop} gives a subgroup of $A_i$ of
order divisible by $p^{a(r_i-1)}$. Squaring these orders and
multiplying gives the assertion.
No uniformity of $c$ over varying subtuples is used in this
divisibility, which holds at every $m\ge a$.
\end{proof}

\section{Code and reproducibility}
The Zenodo supplement \cite{data},
\href{https://doi.org/10.5281/zenodo.25250981}{doi:10.5281/zenodo.25250981},
contains optional independent checks for Theorem~\ref{conductor43}.
The chord calculation and finite field tables above do not require
the script. The global rank and order data remain external. From
the archive root run
\begin{center}
\texttt{python3 XIb/checks/curve43.py}
\end{center}
with Python 3.10 or later, using the standard library with
assertions enabled. The expected output is
\path{XIb/checks/curve43.txt}. The script computes the integral
invariants, the two finite field counts, the discriminant test,
the multiples up to $19P$ over $\QQ$ by exact fractions and the
seven multiples modulo $97$. It also checks the valuations of
both coordinates at $13$. Rank, optimality, the bound
on analytic prime factors and the published verification of
the $13$-part of the Birch and Swinnerton-Dyer formula are cited
separately. The script
does not compute division fields or their class groups.

\section{Conclusions}
A local scalar and the vanishing of bad-prime local cohomology
turn the unramified condition into a strict Selmer condition.
The local index explains the persistence of two nonzero levels
of torsion in the example even after the field level increases
arbitrarily. The quotient $B_{m,a}$ records only the part detected
by equivariant maps to the prescribed module. For number fields the change in the
multiplicative local conditions is governed by the difference
$m-a$ and the discriminant exponents. One global residual scalar suffices for stabilization with
local conditions defined by inertia kernels. A scalar nontrivial
only in characteristic zero still yields both growth rates up
to bounded errors. The fine Selmer interpretation identifies the
first rate for all elliptic curves, including at bad and anomalous
primes. The method leaves
the other class group quotients and the distribution of the
positive indices $d_p$ undetermined.

\section*{Use of artificial intelligence}
ChatGPT and Codex assisted with literature searches, the exploration
and review of arguments, finite computations and editing. The assistance included developing and
checking the arguments for bounded control, the detected quotient
and its relation to fine Selmer groups. The script in the
supplement tests only the stated arithmetic in the example.

\end{document}